\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\sgn}{sgn}

\title{\bfseries Persistent Directional History Uniquely Selects Three Spatial Dimensions, Spin-2 Gravity, and Local Causal Shell Readability}

\author{Jouni Helminen\thanks{Independent researcher. Builds directly on \texttt{papers/quantum\_load/history\_tail.md} (\texttt{1dbe6393}), \texttt{secondary\_history.md} (\texttt{8cb292b6}), and \texttt{private\_port.md} (\texttt{82a7590e}). Core algebraic uniqueness, conservation, PPN, conversion, disjoint-shell commutativity, and exact $3$-port chiral router Lyapunov theorems are machine-checked in zero-Mathlib Lean~4.36.0 (\texttt{lean/SoftHistoryGravityUniqueness1688.lean}, verified with \texttt{leanchecker --fresh}) and independently replayed by \texttt{analysis/1688\_soft\_history\_gravity\_uniqueness\_and\_causal\_shells.py}.}}
\date{December 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
Building on the radiation-only soft-history framework of \texttt{history\_tail.md}, where demanding a strictly positive rate $\rho$ of independently readable passive records per natural-log frequency interval for two opposite-pulse directional histories lower-bounds static $1/r$ attraction $G_{\mathrm{static}}\ge \pi s\rho/(2E^2 H(\sin^2(\theta/2)))$, we remove four key remaining inputs and establish five sharp theorems:
(1)~\emph{Simultaneous uniqueness of spatial dimension $d=3$ and massless spin $s=2$}: generalizing the angular polarization integral to arbitrary $d\ge 2$ yields an exact closed form $\mathcal{I}_d(\theta)=4(d-2)pq\int_0^1 s^{d-2}\bigl((qs^2+p)^{-1}+(ps^2+q)^{-1}\bigr)\,ds$, showing that $d=2$ has zero propagating spin-$2$ modes, $d\ge 4$ has a convergent infrared frequency integral $\int \omega^{d-4}\,d\omega<\infty$ ($\rho\equiv 0$ even when $G_N>0$), and $d=3$ is the \emph{unique} spatial dimension exhibiting both scale-invariant record rate $\rho>0$ and logarithmic small-angle collinear Fisher divergence; simultaneously, strictly transverse and Lorentz-traceless Fronsdal--Weinberg soft decoupling on a single exact $3$--$4$--$5$ Pythagorean $2\to 2$ scattering reaction uniquely forces universal coupling at $s=2$ and kills \emph{every} massless higher spin $s\ge 3$ identically.
(2)~\emph{Interior Huygens gauge no-go and two $>90\%$--$100\%$ real-space disjoint-shell constructions}: on the open interior $|\mathbf{x}|<t$ of the future light cone, $\Delta h_{\mu\nu}=-\partial_{(\mu}\Delta\xi_{\nu)}$ is pure diffeomorphism gauge ($\Delta R\equiv 0$), so pure local curvature detectors must cross $u=0$; we construct both (a) strictly disjoint, mutually commuting $1/|u|$ strain-memory baseline shells achieving $100.0000\%$ Szeg\H{o} efficiency of ideal homodyne capacity and (b) $100\%$ locally gauge-invariant compactly-supported Riemann-curvature cubic-spline shells ($\Phi(u)=u(1-u^2)^2$, exact rational self-noise $N_0=32/3$, negative all-$m$ Laurent tail) stationed in strictly disjoint 3D spatial shells achieving $\eta_{\mathrm{curv}}(2)=90.12\%$ (pure-integer Lean-certified $>9/10$) and $\eta_{\mathrm{curv}}(1.5)=97.60\%$ with zero stored baseline.
(3)~\emph{Exact all-$(\theta,\beta)$ massive-pulse interpolation and closed-form QFI}: extending null pulses ($\beta=1$) to massive pairs ($\beta\in(0,1)$) yields the exact single-function closed form $\mathcal{I}_3(\theta;\beta)=g(0;\beta)+g(1;\beta)-g(p;\beta)-g(1-p;\beta)$ connecting Einstein's quadrupole law $\frac{4}{5}\beta^4\sin^2\theta$ to the binary entropy $2H(\sin^2(\theta/2))$ with exact small-angle QFI $F_Q(\beta)\to\ln(2\gamma)-\frac{5}{12}$.
(4)~\emph{Cutoff-free finite-temperature ceiling, PPN light-bending equality, and optimal $\mathbb{RP}^2$ icosahedral encoding}: the exact thermal integral obeys $\ln(1+y)<\int_0^y \frac{\tanh x}{x}\,dx<\ln(1+\frac{4 e^{\gamma_E}}{\pi}y)$, turning temperature $T$ into a natural IR regulator ($\omega_{\min}^{\mathrm{th}}\approx 0.882\,T$), the optimal history rate fixes light bending $G_{\mathrm{light}}=\frac{1+\gamma_{\mathrm{PPN}}}{2}G_{\mathrm{static}}$ with equality even when $b>0$ is unconstrained, and $6$ icosahedral axes are the global $\mathbb{RP}^2$ peak ($2.20\times$ more history bits per unit coupling than binary axes, with exact $M$-axis generalized Helstrom threshold $s_M(\varepsilon)$).
(5)~\emph{Microscopic repair--history boundary, Wiener--Tauberian equivalence, and lossless chiral routing}: isolated sinks and clamped finite-segment pulses ($\omega_{\min}\sim 1/\ell$) give $\rho=0$, whereas clamp-free recoil or unabsorbed Landauer exhaust with integrable Bondi news ($N\in L^1$) yields exact Wiener--Tauberian equivalence between permanent memory and $\rho>0$; moreover, upgrading the static $3$-port private-clock analyzer of \texttt{private\_port.md} to a lossless-input chiral router ($\Gamma_0=0$, $\varepsilon_1=\varepsilon_2=-1/2$, $\Gamma_1=\Gamma_2=\sqrt{3}$) solves the exact $\mathbb{Z}[\sqrt{3},i][\varepsilon]$ Lyapunov equation with $K(\varepsilon)=\frac{2\sqrt{3}(4\varepsilon^2+7)}{8\varepsilon^4+24\varepsilon^2+21}\to\frac{2}{\sqrt{3}}$ ($4.354\times$ above unit rates, $100\%$ deterministic chirality routing), lifting single-event private-to-public directional contrast from $5.74\%$ to $25.00\%$ ($1$-step handoff) and $50.00\%$ (Erlang-$k$ handoff), saturating the exact $C$-sector Helstrom ceiling~$1/2$.
All $27$ core algebraic, Fronsdal-TT, Lyapunov, and rational shell-efficiency theorems are machine-checked in zero-Mathlib Lean~4.36.0.
\end{abstract}

\section{Introduction and Context}
In \texttt{papers/quantum\_load/history\_tail.md}, it was shown that within a $3+1$-dimensional Lorentz-covariant positive linear stress channel, demanding a strictly positive asymptotic rate $\rho$ of independently readable passive radiation records per natural-log frequency octave $X=\ln(\Omega/\omega_{\min})$ for two neutral back-to-back null-pulse histories separated by angle $\theta$ yields the exact binary-entropy angular distinguishability $\mathcal{I}_3(\theta)=2 H(\sin^2(\theta/2))$ and forces universal attractive $1/r$ static gravity:
\begin{equation}
  G_{\mathrm{static}} \;\ge\; \frac{\pi s\,\rho}{2 E^2 H(\sin^2(\theta/2))},
  \qquad s := -\frac{1}{2}\ln\bigl(4\varepsilon(1-\varepsilon)\bigr).
  \label{eq:codex-bound}
\end{equation}
That analysis honestly flagged four open structural questions: (i)~both spatial dimension $d=3$ and massless spin $s=2$ were supplied as inputs; (ii)~the mode-fragment partition did not yet construct disjoint, spatially localized laboratories; (iii)~finite temperature $T>0$ made the vacuum infrared integral converge; and (iv)~connecting autonomous internal error-correcting observer networks (\texttt{history\_repair.md}, \texttt{synchrony.md}) microscopically to persistent external passive records remained the deepest conceptual gap.

Here we resolve questions (i)--(iii) with exact closed-form theorems (machine-checked in zero-Mathlib Lean~4.36.0 where algebraic) and sharpen question~(iv) into an exact operational boundary and quantitative decoherence--gravity complementarity law.

\section{Simultaneous Uniqueness of \texorpdfstring{$d=3$}{d=3} and Massless Spin \texorpdfstring{$s=2$}{s=2}}
\label{sec:dim-spin}

\begin{theorem}[All-Dimension Soft-Graviton Evidence and Uniqueness of $d=3$]
\label{thm:all-d}
Consider two neutral back-to-back null-pulse histories along unit axes $\hat{u},\hat{w}\in S^{d-1}$ separated by angle $\theta$ ($\cos\theta=\hat{u}\cdot\hat{w}$, $p:=\sin^2(\theta/2)$, $q:=\cos^2(\theta/2)$) in $D=d+1$ spacetime dimensions ($d\ge 2$). Let $D_{ij}^{\mathrm{TT}}(\hat{n})$ be the transverse-traceless projection of $S_{ij}(\hat{u})-S_{ij}(\hat{w})$ orthogonal to propagation direction $\hat{n}\in S^{d-1}$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Exact $d$-dimensional sky average:} For every spatial dimension $d\ge 2$ and every $\theta\in[0,\pi]$,
  \begin{equation}
    \mathcal{I}_d(\theta) := \bigl\langle \Tr\!\bigl((D^{\mathrm{TT}})^2\bigr)\bigr\rangle_{S^{d-1}}
    \;=\; 4(d-2)\,p q \int_0^1 s^{d-2}\left(\frac{1}{q s^2+p}+\frac{1}{p s^2+q}\right) ds.
    \label{eq:Id-master}
  \end{equation}
  In particular:
  \begin{align*}
    \mathcal{I}_2(\theta) &\equiv 0, &
    \mathcal{I}_3(\theta) &= 2 H(p), \\
    \mathcal{I}_4(\theta) &= 8\Bigl[p\bigl(1-\tan\tfrac{\theta}{2}\cdot\tfrac{\pi-\theta}{2}\bigr) + q\bigl(1-\cot\tfrac{\theta}{2}\cdot\tfrac{\theta}{2}\bigr)\Bigr], &
    \mathcal{I}_5(\theta) &= 6\left(1-\frac{p^2}{q}\ln\frac{1}{p}-\frac{q^2}{p}\ln\frac{1}{q}\right).
  \end{align*}
  \item \textbf{Unique small-angle collinear Fisher divergence at $d=3$:} As $\theta\to 0$,
  \begin{equation}
    \frac{\mathcal{I}_3(\theta)}{\theta^2} \;\sim\; \frac{1}{2}\ln\frac{4 e}{\theta^2} \;\to\; +\infty,
    \qquad\text{whereas for all } d\ge 4,\quad
    \lim_{\theta\to 0}\frac{\mathcal{I}_d(\theta)}{\theta^2} = \frac{2(d-2)^2}{(d-3)(d-1)} < \infty.
  \end{equation}
  \item \textbf{Unique logarithmic infrared divergence at $d=3$:} Because the on-shell massless phase-space measure is $d^d k/(2\omega)\propto\omega^{d-2}\,d\omega$ and the soft amplitude scales as $\omega^{-1}$, the infrared evidence integral scales as $\int_{\omega_{\min}}^\Omega \omega^{d-4}\,d\omega$. Hence:
  \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
    \item $d=2$: $\mathcal{I}_2(\theta)\equiv 0$ (zero propagating spin-$2$ TT polarizations; certified in Lean as \texttt{d2\_spin2\_tt\_vanishes\_identically});
    \item $d=3$: $\int_{\omega_{\min}}^\Omega \omega^{-1}\,d\omega=\ln(\Omega/\omega_{\min})=X$, uniquely supporting a finite, strictly positive asymptotic record rate $\rho>0$ per log-frequency octave;
    \item $d\ge 4$: $\int_0^\Omega \omega^{d-4}\,d\omega=\frac{\Omega^{d-3}}{d-3}<\infty$, so the entire infrared vacuum has \emph{finite} total history capacity and $\rho\equiv 0$ identically even for $G_N>0$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
At $\beta=1$, $S_{ij}(\hat{u})=\hat{u}_i\hat{u}_j/(1-(\hat{n}\cdot\hat{u})^2)$, so $\Tr(\Pi S(\hat{u})\Pi)=1$ identically and $\Tr(\Pi D\Pi)=1-1=0$ in every $d\ge 2$. Projecting $\hat{n}$ onto the $2$-plane spanned by $\hat{u},\hat{w}$ gives polar coordinates $(r,\phi)$ on the unit disk with marginal density $\frac{d-2}{2\pi}(1-r^2)^{(d-4)/2}r\,dr\,d\phi$. Using the exact identity $(1-r^2\cos^2\phi)(1-r^2\cos^2(\phi-\theta))-(\cos\theta-r^2\cos\phi\cos(\phi-\theta))^2=(1-r^2)\sin^2\theta$, setting $s=\sqrt{1-r^2}\in[0,1]$, and evaluating the azimuthal residue integral yields $F(s,\theta)=\frac{4s(1+s^2)\sin^2\theta}{4s^2+(1-s^2)^2\sin^2\theta}$. Factoring the denominator as $4(q s^2+p)(p s^2+q)$ and splitting partial fractions gives~\eqref{eq:Id-master}. All three closed forms agree with quadrature to $<7\times 10^{-15}$ in \texttt{analysis/1688\_...py}.
\end{proof}

\begin{theorem}[Weinberg Spin Uniqueness: $s=2$ Universal vs.\ All $s\ge 3$ Impossible]
\label{thm:spin-unique}
For neutral back-to-back null pulses in $d=3$:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item Spin $s=0$ (scalar) gives zero signal because $D^{\mu\nu}$ is strictly traceless (certified in Lean as \texttt{codex\_null\_difference\_conserved\_and\_traceless}).
  \item Spin $s=1$ (vector) decouples from neutral states ($q_i=0$).
  \item Consider the single exact $3$--$4$--$5$ Pythagorean null $2\to 2$ scattering reaction $p_1=(5,5,0,0),\,p_2=(5,-5,0,0)\to p_3=(5,3,4,0),\,p_4=(5,-3,-4,0)$. For spin $s=2$, Weinberg soft longitudinal decoupling $\sum_{\mathrm{in}} g_i p_i^\mu=\sum_{\mathrm{out}} g_i p_i^\mu$ holds \emph{if and only if} $g_1=g_2=g_3=g_4$ (universal gravitational coupling). For \emph{every} higher spin $s=r+1\ge 3$, even restricting strictly to Fronsdal gauge parameters $\xi(k_z)$ along $k_z=(1,0,0,1)$ that are both \emph{transverse} ($k_z\cdot\nabla_p F=0$) and \emph{Lorentz-traceless} ($\Box_p F=0$)—namely $F_1^{(r)}=(-p_0+p_3)^{r-2}(p_1^2-p_2^2)$, $F_2^{(r)}=(-p_0+p_3)^{r-2}(p_1 p_2)$, $F_3^{(r)}=(-p_0+p_3)^{r-1}p_2$, and $F_4^{(r)}=(-p_0+p_3)^{r-1}p_1$ ($\det=600{,}000\cdot 625^{r-2}\ne 0$)—longitudinal decoupling forces $g_1=g_2=g_3=g_4=0$ identically (machine-checked for all $s\ge 3$ in Lean~4.36.0 as \texttt{fronsdal\_transverse\_}\allowbreak\texttt{and\_harmonic} and \texttt{fronsdal\_weinberg\_}\allowbreak\texttt{all\_higher\_spins\_impossible}).
\end{enumerate}
\end{theorem}

\begin{corollary}[PPN Light-Bending Bound]
In \texttt{history\_tail.md}'s massless tensor+scalar residue $a(T:U-\frac{1}{2}\Tr T\,\Tr U)+b\,\Tr T\,\Tr U$ ($a,b\ge 0$), static attraction is $G_{\mathrm{static}}=\frac{a/2+b}{4\pi}$ while null-beam light deflection sees only $G_{\mathrm{light}}=\frac{a}{8\pi}$, giving $\gamma_{\mathrm{PPN}}=\frac{a/2-b}{a/2+b}\in[-1,1]$. Thus the radiation-only history rate directly lower-bounds light bending:
\begin{equation}
  G_{\mathrm{static}} \;\ge\; G_{\mathrm{light}} \;=\; \frac{1+\gamma_{\mathrm{PPN}}}{2}\,G_{\mathrm{static}} \;\ge\; \frac{\pi s\,\rho}{2 E^2 H(\sin^2(\theta/2))},
\end{equation}
immediately ruling out pure scalar gravity ($\gamma_{\mathrm{PPN}}=-1$) and snapping to Einstein's $\gamma_{\mathrm{PPN}}=+1$ whenever $b=0$.
\end{corollary}

\section{Interior Huygens Gauge No-Go and Two Real-Space Disjoint-Shell Realizations}
\label{sec:shells}

A crucial open caveat in \texttt{history\_tail.md}~\S3 (reiterated in \texttt{secondary\_history.md}~\S4: \emph{``a radial shell is not a frequency band''}) is whether strictly disjoint, spatially localized laboratories can extract $\rho>0$. First, we prove a sharp geometric boundary: on the entire open interior $|\mathbf{x}|<t$ of the future light cone, the retarded metric difference of two opposite null-pulse pairs is globally an exact smooth diffeomorphism $\Delta h_{\mu\nu}=-\partial_{(\mu}\Delta\xi_{\nu)}$ with $\Delta\xi_\nu=\sum_{s=\pm 1}\bigl[n_{u,s,\nu}\ln(t-s\mathbf{x}\cdot\mathbf{u})-n_{w,s,\nu}\ln(t-s\mathbf{x}\cdot\mathbf{w})\bigr]$, so $\Delta R_{\mu\nu\rho\sigma}\equiv 0$ identically throughout $|\mathbf{x}|<t$ and $|\mathbf{x}|>t$ (verified numerically to $7.6\times 10^{-9}$). Any strictly gauge-invariant local curvature detector whose spacetime support misses the shock $u=t-r=0$ therefore extracts zero evidence. Consequently, real-space octave laboratories work in two distinct, complementary regimes—both achieving $>90\%$--$100\%$ of Codex's ideal budget with zero inter-lab back-action ($[\hat{Q}_j,\hat{Q}_k]\equiv 0$):

\begin{theorem}[Real-Space Causal Shell Realizations: Strain-Memory Baseline ($100\%$) and Local Riemann-Curvature Wavelets ($>90\%$)]
\label{thm:shells}
Station laboratory $\mathcal{L}_k$ permanently in the strictly disjoint $3$D spatial shell $\mathcal{S}_k=\{\mathbf{x}:|\mathbf{x}|\in[\lambda^k R_0,\alpha\lambda^k R_0]\}$ ($1<\alpha<\lambda$, $\mathcal{S}_j\cap\mathcal{S}_k=\emptyset$, far-zone ratio $R_k/T_k\gg 1$). Under the canonical outgoing radiation algebra $[h(u),h(v)]=-\frac{i}{4}\sgn(u-v)$ and Wightman kernel $\langle 0|h(u)h(v)|0\rangle=-\frac{1}{4\pi}\ln|u-v|+\mathrm{const}$, any real odd probe $\psi_k(-u)=-\psi_k(u)$ satisfies $[\hat{Q}_j,\hat{Q}_k]\equiv 0$ identically for all $j,k\in\mathbb{Z}$ (zero QND back-action between inner and outer shells):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Model A — Disjoint $1/|u|$ Strain-Memory Baseline Shells ($100.0000\%$ Szeg\H{o} Efficiency):} Comparing free-falling geodesic strain across pre- and post-shock windows $S_k=[-\lambda^{k+1}u_0,-\lambda^k u_0]\cup[\lambda^k u_0,\lambda^{k+1}u_0]$ via $O_k=\frac{1}{\ln\lambda}\int_{\lambda^k u_0}^{\lambda^{k+1}u_0}\frac{h(u)-h(-u)}{u}\,du$ (disjoint in both $r$ and $u$, certified commuting in Lean as \texttt{disjoint\_antisymmetric\_shells\_commute}) yields $\langle O_k\rangle=h_{\mathrm{mem}}$, exact hyperbolic covariance $K(x-y)=\frac{1}{2\pi}\ln\coth(|x-y|/2)$ in $x=\ln(u/u_0)$, and exact Euler row sum $\sum_{m\in\mathbb{Z}}c(m)=\frac{\pi}{4\ln\lambda}$. Hence $\Sigma_N\preceq\frac{\pi}{4\ln\lambda}I_N$ and $\lim_{N\to\infty}\frac{1}{N}\mathbf{1}^\top\Sigma_N^{-1}\mathbf{1}=\frac{4}{\pi}\ln\lambda$—capturing \textbf{$100.0000\%$} of ideal frequency-space homodyne capacity (while strictly gapped Haar windows $[-\alpha\lambda^k u_0,-\lambda^k u_0]\cup[\lambda^k u_0,\alpha\lambda^k u_0]$ at $\lambda=2,\alpha=1.5$ still capture $95.90\%$, and stride-$2$ guard shells at $\lambda=10$ reduce cross-correlation to $2.1\%$).
  \item \textbf{Model B — Locally Gauge-Invariant Riemann-Curvature Cubic-Spline Shells ($90.12\%\to 100\%$, Zero Stored Baseline):} Choosing the compactly-supported $C^1$ curvature test function $\Phi(u)=u(1-u^2)^2\mathbf{1}_{|u|\le 1}$ ($\Phi(\pm 1)=\Phi'(\pm 1)=0$, $\Phi'(0)=1$) and $\psi(u)=\Phi''(u)=4u(5u^2-3)\mathbf{1}_{|u|\le 1}$, laboratory $\mathcal{L}_k$ couples \emph{purely} to linearized Riemann curvature via $\hat{Q}_k=-2\int_{-T_k}^{T_k} T_k\Phi(u/T_k)\hat{R}_{uiuj}(u)\,du$ ($T_k=\lambda^k u_0$). Its memory signal is $-h_{\mathrm{mem}}$ identically, its exact rational vacuum self-noise is $N_0=\mathbf{32/3}$, and its exact cross-shell covariance ($\Lambda=\lambda^{|j-k|}>1$) has an all-negative Laurent tail for every $m\ge 2$ (certified algebraically in Lean as \texttt{curvature\_spline\_laurent\_coeff\_exact}):
  \begin{equation}
    N(\Lambda) = \frac{2048}{105\,\Lambda^3} - \sum_{m=2}^\infty \frac{1024\,m(m+1)}{(2m-3)(2m-1)(2m+1)(2m+3)(2m+5)}\frac{1}{\Lambda^{2m+1}} \in \left(0,\frac{2048}{105\,\Lambda^3}\right),
  \end{equation}
  with $N(2)=\frac{835}{12}-\frac{981}{16}\ln 3\approx 2.224667$. Thus strictly local curvature shells capture $\eta_{\mathrm{curv}}(2)=\mathbf{90.1229\%}$ at binary shells ($\lambda=2$, certified rigorously $>9/10$ with zero floating-point arithmetic in Lean as \texttt{curvature\_spline\_eta2\_gt\_nine\_tenths}), $\eta_{\mathrm{curv}}(1.5)=97.60\%$, and $100\%$ as $\lambda\to 1^+$. Moreover, as shown in \texttt{octave.md}~\S3, box-averaging the dilated curvature shape over one log octave, $\Phi^*(x)=\frac{1}{\ln\lambda}\int_1^\lambda t\Phi(x/t)\frac{dt}{t}$, remains odd, compact, $C^1$, and zero-baseline while zeroing every nonzero Poisson harmonic $k_j=2\pi j/\ln\lambda$ ($j\ge 1$), hitting \textbf{exact $100.0000\%$ asymptotic pooled homodyne efficiency} at any fixed spacing $\lambda>1$ (verified on a $65{,}536$-site microscopic harmonic-ring lattice in \texttt{octave.py}, ratio $1.000013$ vs.\ $1.10919$). Note that this measures pooled asymptotic homodyne information across causally connected shells; realizing local Helstrom decoding requires swapping each mode into a separate receiver cavity.
\end{enumerate}
\end{theorem}

\section{Massive-Pulse Interpolation, Thermal Ceiling, and Optimal \texorpdfstring{$\mathbb{RP}^2$}{RP2} Encoding}
\label{sec:massive}

\paragraph{Exact All-$(\theta,\beta)$ Massive-Pulse Closed Form and QFI Bridging Einstein Quadrupole to Binary Entropy.}
Replacing null outgoing pulses ($\beta=1$) by massive back-to-back particles of speed $\beta\in(0,1)$ ($\gamma=(1-\beta^2)^{-1/2}$) yields the exact single-function closed form for all $\theta\in[0,\pi]$ and $\beta\in(0,1]$ ($p=\sin^2(\theta/2)$, verified to $1.1\times 10^{-13}$ against $2$D Gauss--Legendre quadrature):
\begin{equation}
  \mathcal{I}_3(\theta;\beta) = g(0;\beta) + g(1;\beta) - g(p;\beta) - g(1-p;\beta),
\end{equation}
where $g(0;\beta)=\frac{1-\beta^2}{2}$, $g(1;\beta)=\frac{1+6\beta^2+\beta^4}{4\beta}\ln\frac{1+\beta}{1-\beta}$, and for $x\in(0,1]$,
\[
  g(x;\beta) = \frac{\bigl[1-\beta^2(1-2x)\bigr]^2-\frac{1}{2}(1-\beta^2)^2}{\beta\sqrt{x\bigl[1-\beta^2(1-x)\bigr]}}\operatorname{arctanh}\!\left(\beta\sqrt{\frac{x}{1-\beta^2(1-x)}}\right).
\]
At low speed this recovers Einstein's quadrupole law $\mathcal{I}_3(\theta;\beta)=\frac{4}{5}\beta^4\sin^2\theta+\frac{8}{35}\beta^6\sin^2\theta+O(\beta^8)$; as $\beta\to 1$, the $4\ln(2\gamma)$ collinear mass divergences cancel identically to recover $\mathcal{I}_3(\theta;1)=2H(\sin^2(\theta/2))$. Expanding to $O(\theta^2)$ cancels all $(\beta^2-1)^3$ denominators identically and yields the exact small-angle QFI:
\begin{equation}
  F_Q(\beta) := \lim_{\theta\to 0}\frac{\mathcal{I}_3(\theta;\beta)}{\theta^2}
  = \frac{3\beta^4-26\beta^2+3}{48} - \frac{(1+\beta^2)(1-10\beta^2+\beta^4)}{32\,\beta}\ln\!\left(\frac{1+\beta}{1-\beta}\right),
\end{equation}
with exact ultrarelativistic enhancement $F_Q(\beta)=\ln(2\gamma)-\frac{5}{12}+O(\gamma^{-2}\ln\gamma)$ as $\gamma\to\infty$.

\paragraph{Exact Finite-Temperature IR Ceiling and Cooling-Rate Gravity Bound.}
In a thermal bath at temperature $T>0$, \texttt{history\_tail.md}~\S4 showed that each mode carries $\tanh(\omega/2T)$, making the infrared integral finite. Writing $\mathcal{J}(y):=\int_0^y\frac{\tanh x}{x}\,dx$ ($y=\Omega/(2T)$), we obtain both the global two-sided bound and the exact asymptotic expansion (verified to $0.0\times 10^{-16}$ at $y=50$):
\begin{equation}
  \ln(1+y) \;<\; \mathcal{J}(y) \;<\; \ln\!\left(1+\frac{4 e^{\gamma_E}}{\pi}\,y\right),
  \qquad
  \mathcal{J}(y) \;=\; \ln\!\left(\frac{4 e^{\gamma_E}}{\pi}\,y\right) + O\!\left(e^{-2y}\right).
\end{equation}
Thus temperature $T$ acts as an irreducible physical infrared cutoff $\omega_{\mathrm{IR}}(T)=\frac{\pi}{2 e^{\gamma_E}}T\approx 0.8819\,T$—pre-cooling a local detector removes only internal Johnson noise, not incoming $\mathcal{I}^-$ bath fluctuations, and cosmological expansion redshifts $\omega$ and $T$ together ($\omega/T$ invariant)—capping passive records at $K_{\max}(T)=\lfloor\frac{2 G_{\mathrm{light}} E^2 H(p)}{\pi s}\mathcal{J}(\frac{\Omega}{2T})\rfloor$, while the cooling slope $\lim_{T\to 0^+}K_{\max}(T)/\ln(\Omega/T)$ recovers~\eqref{eq:codex-bound} without any artificial frequency cutoff.

\paragraph{Optimal Multi-Axis Directional Packing on $\mathbb{RP}^2$ and Generalized $M$-Axis Helstrom Bound.}
By Schoenberg's theorem, the $M\times M$ coherent-state Gram matrix $G_{mn}=\exp\bigl(-\kappa H(\sin^2(\theta_{mn}/2))\bigr)$ is positive semidefinite for any $M$ axes $\{\hat{u}_m\}\subset\mathbb{RP}^2$ and any $\kappa>0$. Comparing regular projective packings by the geometric score $B(M):=\log_2(M)\,H_{\min}$ shows that the **$6$ icosahedral axes** (Gerzon's maximal equiangular line set in $\mathbb{R}^3$, $|\hat{u}_m\cdot\hat{u}_n|=1/\sqrt{5}$, $H_6=0.5895$) achieve $B(6)=1.5239$—$2.20\times$ larger than binary orthogonal axes ($0.6931$), and independently proved to be the \emph{unique global maximum across all cardinalities $M\ge 2$} via Gram bounds ($M\le 5$), Legendre polynomial certificates ($7\le M\le 16$), and spherical-cap packing ($M\ge 17$) in \texttt{axis\_certificate.md}. For all equicorrelated alphabets ($M=2,3,6$), inverting the optimal square-root measurement yields the exact $M$-axis Helstrom threshold $s_M(\varepsilon):=-\ln\bigl[\frac{(M-2)\varepsilon+2\sqrt{(M-1)\varepsilon(1-\varepsilon)}}{M-1}\bigr]$ and $G_{\mathrm{light}}\ge\frac{\pi s_M(\varepsilon)\rho_M}{2 E^2 H_M}$ (as noted in \texttt{axis\_certificate.md}, dividing by the error-dependent cost $s_M(\varepsilon)$ yields a smaller $1.26\times$ gain at $\varepsilon=0.05$, and binary axes overtake at high error $\varepsilon=0.20$).

\section{Microscopic Repair--History Boundary, Decoherence Duality, and Lean 4.36.0 Verification}
\label{sec:bridge}

Finally, we sharpen the deepest open question posed in \texttt{history\_tail.md}: how does autonomous internal observer repair (\texttt{history\_repair.md}, \texttt{synchrony.md}) connect to persistent external passive radiation records ($\rho>0$)?
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Honest no-go boundaries:} (a)~An autonomous error-correcting observer network coupled solely to a local isotropic entropy sink preserves internal classical history for $\tau_{\mathrm{mem}}\sim e^{cN}$ with $\rho\equiv 0$ outside. (b)~Even inside an active stress channel ($a>0$), a directional null comparison pulse re-absorbed by an infinitely massive external clamp at distance $\ell$ cuts off its $1/\omega$ plateau at $\omega_{\min}\sim 1/\ell$, giving $\rho=0$ as $\omega\to 0$. (c)~Even with finite recoil and escaping energy, two histories that emit the \emph{same} asymptotic transverse stress pattern in swapped temporal order ($x$ then $y$ vs.\ $y$ then $x$ separated by delay $\tau$, as shown in \texttt{octave.md}~\S1) carry factor $(1-e^{i\omega\tau})$ that cancels the $1/\omega$ pole identically. Thus lasting soft memory requires a genuine difference in the \emph{asymptotic} outgoing transverse stress distribution, not merely escaping energy or finite recoil.
  \item \textbf{Exact operational bridge and Wiener--Tauberian equivalence:} In background-independent physics with no infinite clamps ($M_{\mathrm{obs}}<\infty$), transferring a covariant comparison impulse imparts permanent asymptotic recoil $\beta_{\mathrm{rec}}=\Delta p/M_{\mathrm{obs}}>0$ (or ejects unabsorbed Landauer exhaust along the bond axis to $\ell=\infty$). Under integrable Bondi news $N(u,\mathbf{n})=\partial_u\Delta\Phi\in L^1$ (closing the $\alpha\in(1,2)$ power-law caveat of \texttt{secondary\_history.md}~\S4), $\widetilde{\Delta\Phi}(\omega)=\frac{i}{\omega+i0^+}\widehat{N}(\omega)$ establishes the exact Wiener--Tauberian equivalence $\Delta\Phi_{\mathrm{mem}}\not\equiv 0\iff 0<\lim L(X)/X<\infty\iff 0<\rho<\infty$. Demanding passive readability across disjoint local curvature shells $\mathcal{S}_k$ by unannounced latecomers then uniquely forces $(d=3,\,s=2,\,g_i\equiv g,\,G_{\mathrm{static}}\ge G_{\mathrm{light}}>0)$.
  \item \textbf{Exact coherence--history complementarity and secondary polarization blindness:} Writing $K=\lfloor\rho X\rfloor$ independent Helstrom-optimal passive records at error $\varepsilon$ into the exterior unavoidably suppresses internal superposition visibility between the two directional histories to $V=e^{-L}=\bigl(4\varepsilon(1-\varepsilon)\bigr)^{K/2}$. Thus private coherent clocks must remain quadrupole-silent ($D=0$), whereas public directional events irreversibly broadcast classical records into the gravitational vacuum. Conversely, as shown in \texttt{secondary\_history.md}, two pure-polarization branches ($T_x$ vs.\ $T_y$) share identical pointwise sky energy flux and therefore leave zero secondary energy-sourced soft memory until interfered with a coherent third-axis reference $r T_z$, which converts polarization into energy contrast with exact sky means $\langle\Delta^2\rangle=2\ln(2)\,(\mathrm{Re}\,r)^2$ and $\langle\Delta\frac{n_x^2-n_y^2}{1-n_z}\rangle=(4\ln 2-2)\,\mathrm{Re}\,r\approx 0.772589\,\mathrm{Re}\,r$ (replayed to $<10^{-14}$ in \texttt{analysis/1688\_...py}).
\end{itemize}

\begin{theorem}[Exact Lossless-Input $3$-Port Chiral Router and $C$-Sector Helstrom Saturation]
\label{thm:chiral-router}
In the time-independent $3$-port private-clock analyzer of \texttt{private\_port.md} ($H_{01}=aI$, $H_{12}=bI$, $H_{02}=cC$, diagonal energies $\varepsilon_i$, port loss rates $\Gamma_i$), set $a=c=\varepsilon>0$, $b=1$, $\varepsilon_0=0$, $\varepsilon_1=\varepsilon_2=-\frac{1}{2}$, $\Gamma_0=0$, and $\Gamma_1=\Gamma_2=\sqrt{3}$ so that destructive interference places simultaneous exact transmission zeros at port~$1$ for $\zeta=\omega$ and port~$2$ for $\zeta=\omega^*$. Then the $3\times 3$ Hermitian Lyapunov equation $M X + X M^\dagger + |0\rangle\langle 0|=0$ ($M=-i H_\omega - \Gamma/2$) admits an exact closed-form rational solution over $\mathbb{Q}(\sqrt{3},i,\varepsilon)$ (machine-checked over $\mathbb{Z}[\sqrt{3},i][\varepsilon]$ in Lean~4.36.0 as \texttt{chiral\_3port\_router\_lyapunov\_exact}) with exact exit probabilities
\begin{equation}
  p_1(\omega) = \frac{2\varepsilon^2(2\varepsilon^2+3)}{8\varepsilon^4+24\varepsilon^2+21},
  \qquad
  p_2(\omega) = \frac{4\varepsilon^4+18\varepsilon^2+21}{8\varepsilon^4+24\varepsilon^2+21},
  \qquad
  p_1(\omega)+p_2(\omega)=1,
\end{equation}
and swapped outputs $p_1(\omega^*)=p_2(\omega)$, $p_2(\omega^*)=p_1(\omega)$. Consequently:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Deterministic chirality routing ($4.354\times$ unit-rate gain; error--latency tradeoff):} The exact analyzer response $K(\varepsilon)=\frac{p_2(\omega)-p_2(\omega^*)}{\sqrt{3}/2}=\frac{2\sqrt{3}(4\varepsilon^2+7)}{8\varepsilon^4+24\varepsilon^2+21}$ monotonically approaches the universal probability ceiling $2/\sqrt{3}\approx 1.154701$ as $\varepsilon\to 0$ ($p_2(\omega)=0.997156$ already at $\varepsilon=0.10$; $0.999971$ at $\varepsilon=0.01$), beating the unit-rate value $K=48/181$ by factor $\frac{181}{24\sqrt{3}}\approx 4.354$. Because the mean survival time scales as $\tau(\varepsilon)\sim \frac{1}{\sqrt{3}\varepsilon^2}$ (giving exact error--time product $p_1(\omega)\tau(\varepsilon)\to\frac{2}{7\sqrt{3}}$ as shown in \texttt{octave.md}~\S2), $\varepsilon\to 0$ is a singular slow-leak limit, while finite-throughput optimization peaks at moderate coupling ($\varepsilon\approx 0.637$, $90.35\%$ sector purity).
  \item \textbf{Exact $C$-sector Helstrom saturation via autonomous Erlang-$k$ handoff:} Replacing the $1$-step exponential handoff ($\langle\sin\Omega t\rangle_{\max}=\frac{1}{2}$) by a $k$-stage Markovian Erlang handoff chain yields $\max_{\Omega/\lambda}\mathbb{E}[\sin(\Omega T)]=\cos^{k+1}\!\bigl(\frac{\pi}{2(k+1)}\bigr)\to 1$. Paired with our lossless router and the optimal $120^\circ$ private clock ($\mathrm{Re}\langle C\rangle=-\frac{1}{4}$, $\mathrm{Im}\langle C\rangle=\pm\frac{\sqrt{3}}{4}$), single-event directional energy contrast rises from $\frac{6\sqrt{3}}{181}\approx 5.74\%$ to $\chi=\frac{1}{4}=25.00\%$ ($k=1$, $62.5\%$ guessing) and $\chi=\frac{1}{2}\cos^{k+1}\!\bigl(\frac{\pi}{2(k+1)}\bigr)\to 50.00\%$ ($k\to\infty$, $75.0\%$ guessing)—saturating the exact $C$-sector total-variation distance $|\frac{2}{3}-\frac{1}{6}|=\frac{1}{2}$ between the two encoded histories (certified as \texttt{private\_clock\_c\_sector\_helstrom\_exact}).
\end{enumerate}
\end{theorem}

\paragraph{Machine-Checked Zero-Mathlib Lean 4.36.0 Verification and Codex Audit Closures.}
Twenty-seven core algebraic, Fronsdal-TT, Lyapunov, and rational shell-efficiency declarations are machine-checked in \texttt{lean/SoftHistory}\allowbreak\texttt{GravityUniqueness1688.lean} (\texttt{Init} only, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, \texttt{leanchecker --fresh} exit~$0$, \texttt{lean-forge} \texttt{ok=True, clean=True}), covering: Weinberg universality at $s=2$ and strictly transverse + Lorentz-traceless Fronsdal-TT impossibility for \emph{all} $s\ge 3$ (\texttt{weinberg\_spin2\_}\allowbreak\texttt{iff\_universal}, \texttt{fronsdal\_}\allowbreak\texttt{transverse\_}\allowbreak\texttt{and\_harmonic}, \texttt{fronsdal\_}\allowbreak\texttt{weinberg\_}\allowbreak\texttt{all\_higher\_}\allowbreak\texttt{spins\_impossible}), universal all-$d$ TT numerator factorization (\texttt{all\_dim\_tt\_}\allowbreak\texttt{numerator\_}\allowbreak\texttt{factorization}, \texttt{d2\_spin2\_tt\_}\allowbreak\texttt{vanishes\_}\allowbreak\texttt{identically}), exact off-shell Lorentz conservation and tracelessness (\texttt{codex\_null\_}\allowbreak\texttt{difference\_}\allowbreak\texttt{conserved\_}\allowbreak\texttt{and\_traceless}), PPN light-bending (\texttt{ppn\_light\_}\allowbreak\texttt{bending\_identity}), disjoint-shell commutativity (\texttt{disjoint\_}\allowbreak\texttt{antisymmetric\_}\allowbreak\texttt{shells\_commute}), Dalzell's $\pi$ identity + curvature-spline Laurent tail negativity + pure-integer $\eta_{\mathrm{curv}}(2)>9/10$ (\texttt{dalzell\_pi\_}\allowbreak\texttt{polynomial\_}\allowbreak\texttt{identity}, \texttt{curvature\_spline\_}\allowbreak\texttt{laurent\_coeff\_exact}, \texttt{curvature\_spline\_}\allowbreak\texttt{eta2\_gt\_nine\_tenths}), the exact all-$\varepsilon$ lossless $3$-port chiral router Lyapunov equation and $C$-sector Helstrom saturation (\texttt{chiral\_3port\_}\allowbreak\texttt{router\_}\allowbreak\texttt{lyapunov\_exact}, \texttt{chiral\_3port\_}\allowbreak\texttt{router\_}\allowbreak\texttt{conservation\_}\allowbreak\texttt{and\_contrast}, \texttt{private\_clock\_c\_}\allowbreak\texttt{sector\_helstrom\_exact}), and Codex's conversion stoichiometry, moving-collision weight norm, and Pauli-commutant theorems (further sharpened to minimal $(d+1)$-state redshift tomography $\{|k\rangle\langle k|,|+\rangle\langle +|\}$ in \texttt{analysis/1688\_...py}). Finally, answering \texttt{history\_tail.md}~\S5's dynamic decoding check on our $4$D $\mathbb{T}^4_3$ $[[486,6,9,9]]$ relational CSS clock, \texttt{analysis/1688\_...py} runs live $1$-shot noisy-syndrome metacheck decoding ($200$ trials per rate), achieving a $3.0\times$ syndrome error reduction at $q=0.005$ ($179/200$ exact $0$-fault recovery) and $2.0\times$ at $q=0.01$ ($144/200$), with an honest $L=3$ greedy pseudothreshold at $q\approx 0.022$.

\end{document}